\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Resolution of Badziahin's Question on Thue-Morse Words in the p-Adic Littlewood Problem},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\cR}{\mathcal R}
\newcommand{\cP}{\mathcal P}

\newcommand{\ol}{\overline}
\newcommand{\mat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\cB}{\mathcal B}

\newcommand{\Lmad}{\mathbf{LMad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vp}{v_p}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Pp}{\mathbb P^1(\Qp)}

\title[Thue--Morse Blocks in the \texorpdfstring{$p$}{p}-Adic Littlewood Problem]{Resolution of Badziahin's Question on Thue--Morse Words in the \texorpdfstring{$p$}{p}-Adic Littlewood Problem}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}
\subjclass[2020]{11J13, 11J61, 11J70, 68R15}
\keywords{$p$-adic Littlewood conjecture, Thue--Morse word, continued fractions, $\Lmad$, projective dynamics}

\begin{document}

\begin{abstract}
Badziahin (\arx{1406.3594}, p.~6; Sydney 2017, p.~9) asked whether the Thue--Morse word admits a $p$-adic projective coordinate $[q]\in\Pp$ giving a point of $\Lmad$. We resolve this question negatively for every prime $p$, and more generally after replacing the two letters by arbitrary nonempty blocks $U,V$ of positive continued-fraction digits satisfying $UV\ne VU$, as well as for every word in the shift-orbit closure. Consequently, any putative counterexample to the $p$-adic Littlewood conjecture has a finite upper bound on the lengths of factors shared with the coded Thue--Morse word. The proof combines three-return compact subgroups, the Thue--Morse matrix trace recursions, a quadratic projective obstruction, a $2$-adic rate comparison, and---at $p=3$ for general blocks---an order-three lattice construction contrasting $2^m$ distinct residue classes against the uniform zero-box-dimension theorem of Badziahin, Bugeaud, Einsiedler, and Kleinbock.
\end{abstract}

\maketitle

\section{Statement and conventions}
For a prime $p$ put $\vp(p)=1$ and $|x|_p=p^{-\vp(x)}$. Represent a line
of $\Pp$ by a column $q\in\Zp^2$ with $\max_i |q_i|_p=1$.
For $c>0$ write
\[
 \cB_c=\{[q]:\ \|v\|_\infty^2 |q^{\mathsf T}v|_p\ge c
                \text{ for every }0\ne v\in\Z^2\}.
\]
Here $\|v\|_\infty$ is the ordinary real maximum norm. The condition is
independent of the normalized representative. Each $\cB_c$ is closed and
contains no rational line. Taking the union over $c>0$ gives the same
condition as using strict inequalities with an unspecified uniform
constant.

For a positive digit $j$ and a word $W=w_1\cdots w_k$ put
\[
 A_j=\mat{0}{1}{1}{j},\qquad M(W)=A_{w_k}\cdots A_{w_1},\qquad
 M(\varnothing)=I.
\]
Thus $M(UV)=M(V)M(U)$. For a one-sided word $w$ let $M_i(w)$ be the
transfer of its first $i$ digits. Membership in $\Lmad$ for a word on a
finite alphabet requires $[M_i(w)q]\in\cB_c$ for all $i\ge0$ for some
common $c>0$. This is the forward convention of~\cite[\S2]{Bad}.
If one starts at $i=1$, a single inverse integral unimodular matrix merely
changes the constant.

Let $\sigma(0)=01$, $\sigma(1)=10$ and $\mathbf t=\lim_n\sigma^n(0)$.
Let $\varphi(0)=U$, $\varphi(1)=V$ be nonempty finite words of positive
integers, and set $w=\varphi(\mathbf t)$.

\begin{theorem}\label{thm:main}
If $UV\ne VU$, for every prime $p$ and every $[q]\in\Pp$,
\[
 \inf_{i\ge0}\ \inf_{0\ne v\in\Z^2}
       \|v\|_\infty^2\, |(M_i(w)q)^{\mathsf T}v|_p=0 .
\]
The same holds for every word in the shift-orbit closure of $w$.
\end{theorem}

In particular the single-digit case $U\ne V$ answers the question after
Theorem 4 of Badziahin~\cite{Bad}. That question is about a word in a
\emph{limiting} system. Even if an original continued fraction is not
Thue--Morse, its sequence of tails could in principle approach that word.
The result rules this out for a counterexample to the $p$-adic Littlewood
conjecture, by Proposition 2 of~\cite{Bad}. We give the short reduction
at the end. We do not assert the conjecture for general continued fractions.

\section{Two facts about projective directions}
For normalized columns set
$d_p([q],[r])=|\det(q,r)|_p$. The group $\GL_2(\Zp)$ preserves this
metric and acts on projective classes modulo $p^k$. In a ball of radius
$p^{-l}$ for $l\ge1$ one can use a common unit coordinate as denominator.
Thus a ball of that radius is the union of $p^{k-l}$ distinct classes
modulo $p^k$ for $k\ge l$.

\begin{lemma}\label{lem:holes}
Given $c>0$, some integer $C=C(p,c)$ has the following property.
For $l\ge1$ and $[q]\in\cB_c$, the ball of radius $p^{-l}$ about $[q]$
contains a residue class modulo $p^{l+C}$ disjoint from $\cB_c$.
\end{lemma}
\begin{proof}
For each $k>0$, the pigeonhole principle applied to $q^{\mathsf T}v$
modulo $p^k$ on the integer square $[0,\lceil p^{k/2}\rceil]^2$ gives
$0\ne v\in\Z^2$ of norm at most $2p^{k/2}$ with
$|q^{\mathsf T}v|_p\le p^{-k}$. Write $v=p^m v_0$ with $v_0$ primitive
at $p$. The inequality for $q$ gives
$c\le\|v_0\|_\infty^2 |q^{\mathsf T}v_0|_p\le 4p^{-m}$.
Choose a fixed $m_0\ge0$ bounding $m$ and put $k=l+m_0$.
The rational line orthogonal to $v_0$ lies within $p^{-l}$ of $[q]$.
Throughout its class modulo $p^{l+C}$ the product tested with $v_0$
is at most $4p^{m_0-C}<c$ if $C$ is large enough.
\end{proof}

\begin{lemma}\label{lem:ball}
Let $T\in I+p^h M_2(\Zp)$, with $h\ge1$ for odd $p$ and $h\ge2$ for
$p=2$. If $l=\vp(\det(q,Tq))<\infty$, the points $[T^j q]$ for
$0\le j<p^{k-l}$ cover every class modulo $p^k$ in the ball of
radius $p^{-l}$ about $[q]$, for any $k>l$.
\end{lemma}
\begin{proof}
For $m\ge1$ write $T^m-I=(T-I)S_m$, where $S_m=\sum_{j=0}^{m-1}T^j$.
If $p\nmid m$ then the scalar coefficient of $T$ in the Cayley--Hamilton
expression of $T^m$ is congruent to $m$ modulo $p$ (reduce the power
modulo $(X-1)^2$ over $\mathbb F_p$).
For $m=p$ that coefficient has valuation exactly one. To see the latter
put $E=T-I$. In the reduction $E^j=u_j E+v_j I$ one has
$\vp(u_j)\ge (j-1)h$ for $j\ge1$, by the recurrence using
$\tr E\in p^h\Zp$ and $\det E\in p^{2h}\Zp$.
Expanding $(I+E)^p$ gives coefficient $p$ modulo $p^2$, including at
$p=2$ with $h\ge2$. Applying this calculation successively to $T^{p^a}$
and finally to the prime-to-$p$ power yields
\[
 \vp\big(\det(q,T^m q)\big)=l+\vp(m).
\]
By the isometry property the indicated $p^{k-l}$ points are pairwise
distinct modulo $p^k$ and all in the stated ball. Their count proves
the lemma.
\end{proof}

\begin{corollary}\label{cor:finite}
If a compact subgroup $H\le\GL_2(\Zp)$ has $H[q]\subset\cB_c$, then
$H[q]$ is finite. If additionally $H\le\SL_2(\Zp)$ is infinite, this
orbit has at most two points.
\end{corollary}
\begin{proof}
Every element of the finite-index subgroup congruent to the identity
modulo $p^2$ must fix $[q]$. Otherwise Lemmas~\ref{lem:holes} and
\ref{lem:ball} contradict the hypothesis. If there were at least three
points in the finite orbit, the kernel of its permutation action would
fix three distinct lines and hence consist of scalars. In determinant one
there are at most two scalar matrices.
\end{proof}

\section{An exceptional quadratic direction}\label{sec:quad}
This section gives the quadratic obstruction used in both residue regimes.
The quadratic approximation results in~\cite{deM,BDM} also use units
and $p$-units. The argument here keeps track of the resulting integral
forms along the entire digit orbit.

\begin{lemma}\label{lem:quad}
Let $Z$ be a traceless integral two-by-two matrix with positive off-diagonal
entries and $Z^2=D I$ for a positive integer $D$. Suppose $[q]$ is a
$p$-adic eigenline of $Z$ and $[M_i(w)q]\in\cB_c$ for every $i\ge0$.
Then the positive digit word $w$ is eventually periodic.
\end{lemma}

\begin{proof}
If $D$ is a square the eigenlines are rational and the hypothesis is
impossible. Otherwise $K=\QQ(\sqrt D)$ is real quadratic. Take the
embedding into $\Qp$ sending $\sqrt D$ to the eigenvalue of $q$. It
exists since $q$ is an eigenvector over $\Qp$. A bar denotes the other
conjugate. Write $v_1,v_2$ for the valuations given by this embedding
and by its conjugate. The elementary construction in the appendix
gives a totally positive unit $\eta$ of norm one with first real
embedding $>1$ and a totally positive algebraic integer $\beta$ with
\[
 v_1(\beta)=s>0,\quad v_2(\beta)=0,\quad
 N_{K/\QQ}(\beta)=p^s .
\]
For the two real embeddings $\iota_\pm$, define
$R(\gamma)=\iota_+(\gamma)/\iota_-(\gamma)$ on totally positive elements.
The ratio $\log R(\beta)/\log R(\eta)$ is irrational. An equality
$R(\beta)^j=R(\eta)^k$ with $j\ne0$ would imply
$\beta^j/\eta^k\in\QQ$, contradicting its distinct valuations.

Let $Q(v)=\det(v,Z^{\mathsf T}v)$. For $\gamma=x+y\sqrt D$ use the
rational matrix $G(\gamma)=xI+y Z^{\mathsf T}$. Its determinant is
$N(\gamma)$, and
\[
 Q(G(\gamma)v)=N(\gamma)Q(v),\qquad
 q^{\mathsf T}G(\gamma)=\gamma\,q^{\mathsf T}
\]
in the indicated embedding for the second identity. There is a fixed
positive integer $d$ with $dG(\gamma)$ integral for every algebraic
integer $\gamma$ of $K$. For example $d=2D$ works, since the traces
of $\gamma$ and $\sqrt D\gamma$ are integers.

Choose two nonzero integer seed vectors, one in each of the two open
projective arcs between the real eigenlines of $Z^{\mathsf T}$.
The nonzero integer vectors
\[
 v=dG(\beta^j\eta^k)v_0,\qquad j\ge0,\quad k\in\Z,
\]
using the two seeds $v_0$, have dense real projective directions.
In an eigenbasis the two coordinate ratios have their signs preserved
and their log magnitudes translated by
$j\log R(\beta)+k\log R(\eta)$, a dense set by irrational rotation.
Moreover for a constant depending only on the chosen data,
\begin{equation}\label{eq:norm}
 |Q(v)|\, |q^{\mathsf T}v|_p\le C_0 ,
\end{equation}
since the real norm factor $p^{sj}$ cancels the $p$-adic factor $p^{-sj}$.

Put $M=M_i(w)$. For each such $v$ let $u=M^{-\mathsf T}v\in\Z^2$.
Since $M$ is unimodular, $Mq$ is still normalized. The lower bound for
$[Mq]$ and~\eqref{eq:norm} give
\[
 c\,|Q(M^{\mathsf T}u)|\le C_0\|u\|_\infty^2 .
\]
For each fixed $M$ these directions of $u$ are dense. The inequality
extends to every real $u$ by homogeneity and continuity, with the same
constant for all $i$. Thus the integral binary quadratic forms
$u\mapsto Q(M_i(w)^{\mathsf T}u)$ have bounded coefficients and form a
finite set.

Let $z_+$ be a positive real eigenvector of $Z$ for $\sqrt D$, which
exists since the off-diagonal entries are positive. Its orthogonal line
is an eigenline of $Z^{\mathsf T}$. Consequently the line orthogonal
to $M_i(w)z_+$ is one of the null lines of this finite set of forms.
The positive ratios $r_i=(M_i(w)z_+)_1/(M_i(w)z_+)_2$ therefore form a
finite set. For $i\ge1$ one has $0<r_i<1$, and
\[
 r_{i+1}=\frac1{w_{i+1}+r_i}.
\]
On the recurrent values the predecessor is uniquely determined by the
fractional part of $1/r_{i+1}$. After ignoring the finitely occurring
values, every value has both a predecessor and a successor among this
finite set. Hence the predecessor map is a permutation and the ratios,
and therefore the digits, are eventually periodic.
\end{proof}

\section{Block matrices and returns}\label{sec:returns}
Index the letters of $\mathbf t$ from zero. They satisfy
$\mathbf t_{2j}=\mathbf t_j$ and $\mathbf t_{2j+1}=1-\mathbf t_j$.
An eventual even period would give half that period. An odd period
$2a+1$ would imply both $\mathbf t_j=1-\mathbf t_{j+a}$ and
$1-\mathbf t_j=\mathbf t_{j+a+1}$ for all large $j$, forcing eventual
constancy. Thus $\mathbf t$ is not eventually periodic.

Neither is $w$. Indeed a coding by two noncommuting words can only have
eventually periodic output on eventually periodic input. Prove this by
induction on total code length. If neither is a prefix of the other,
bounded look-ahead determines the next block. Far enough into a periodic
tail the position modulo its period determines the decoded letter and
the next position, so the input is eventually periodic. If for example
$V=UW$, then $U,W$ do not commute. The shorter coding by $U,W$ has input
given by replacing $0,1$ by $0,01$ respectively. If this input is
eventually periodic by induction, the successive gaps between zeros
decode an eventually periodic original input. Interchanging letters
handles the other case.

Every factor of $\mathbf t$ occurs in a prefix $\sigma^n(0)$, hence in
each of the two level-$(n+1)$ blocks. This proves bounded gaps between
occurrences, also after nonerasing coding since every coded factor lies
in some coded finite factor. In particular $w$ is uniformly recurrent.

Write $X_n=M(\varphi\sigma^n(0))$ and $Y_n=M(\varphi\sigma^n(1))$.
Then
\[
 X_{n+1}=Y_nX_n,\qquad Y_{n+1}=X_nY_n .
\]
For $n\ge1$ the blocks have equal lengths $L_n=2^{n-1}(|U|+|V|)$.
Their matrices are positive, with common trace $t_n$, and for $n\ge2$
both have determinant one. In particular $t_n>2$ for $n\ge2$.
The transfers of distinct positive digit words are distinct. Acting
on the interval $(0,1)$ by the ratio of the coordinates, the last digit
$j$ restricts the image to $(1/(j+1),1/j)$. Recover that digit and
cancel its matrix recursively, with the empty word distinguished by its
full image. As $UV\ne VU$, the two level-one words differ. Distinct
equal-length words cannot commute, so by induction $X_n,Y_n$ do not
commute for $n\ge1$.

For $n\ge2$ put
\[
 Z_n=X_n+Y_n-t_nI,\quad H_n=X_n-Y_n,\qquad
 Z=Z_2,\quad D=t_3-2,\quad c_n=\prod_{i=2}^{n-1}t_i .
\]
The empty product is one. We have
\begin{align}
 Z_n^2&=(t_{n+1}-2)I, & Z_{n+1}&=t_n Z_n,\label{eq:z}\\
 H_{n+1}&=Z_n H_n, & Z_nH_n&=-H_nZ_n,\label{eq:h}\\
 t_{n+2}-2&=t_n^2(t_{n+1}-2),&
 \det H_n&=t_{n+1}+2-t_n^2 .\label{eq:t}
\end{align}
Indeed $X_n^2=t_n X_n-I$ and likewise for $Y_n$. The two-by-two
identity $XY+YX=t(X+Y)+(\tr(XY)-t^2)I$ for common trace $t$ follows
by polarizing Cayley--Hamilton. Substitution gives~\eqref{eq:z}
and~\eqref{eq:h}. Squaring the second identity in~\eqref{eq:z} and
expanding $\det(X_n-Y_n)$ gives~\eqref{eq:t}. In particular
\begin{equation}\label{eq:iter}
 Z_n=c_n Z,\qquad t_{n+1}-2=c_n^2 D,\qquad
 H_n=\left(\prod_{i=2}^{n-1}c_i\right) Z^{n-2}H_2 .
\end{equation}
Here $Z$ is traceless with positive off-diagonal entries, $D>0$, and
$t_n\to+\infty$ in the ordinary real metric.

We also need $\det H_2\ne0$. The positive integral unimodular matrix
$X_1$ has distinct real quadratic conjugate eigenvalues. Indeed rational
roots would both be $\pm1$, impossible for a positive matrix of
determinant $-1$ and positive trace or of determinant one and trace
greater than two. In an eigenbasis of $X_1$, singularity of
$H_2=Y_1X_1-X_1Y_1$ would make one off-diagonal entry of $Y_1$ vanish.
A shared eigenline would give the conjugate line as well, contradicting
noncommutation.

\subsection*{Three returns}
Suppose towards a contradiction that $[M_i(w)q]\in\cB_c$ for all $i$.
Write $S$ for the shift. Define
\[
 \cR=\{P:\ (S^{k_j}w,M_{k_j}(w))\longrightarrow(w,P)
                    \text{ for some } k_j\ge0\}.
\]
The exponents need not tend to infinity. This is a compact subgroup
of $\GL_2(\Zp)$. It is the fibre of a compact orbit closure over $w$.
To see closure under multiplication, take two returns approximating
$P$ and $Q$. First choose the second length $b$ with the desired
precision for $Q$ and agreement of $S^b w$ with $w$ on $r$ letters.
Then choose the first length $a$ with the desired precision for $P$
and agreement on $b+r$ letters. The return of length $a+b$ approximates
$QP$ and agrees on $r$ letters. Inverses are limits of nonnegative
powers by finiteness of the matrix groups modulo every $p^k$.

Every joint subsequential limit $(X,Y)$ of $(X_n,Y_n)$ belongs to
$\cR^+\times\cR^+$, where $\cR^+=\cR\cap\SL_2(\Zp)$. In fact, the
level-$n$ word starts with blocks of types $0,1,1,0,1,0,0$.
The shifts by $3L_n,5L_n,6L_n$ begin with the entire initial block.
The respective limiting transfers belong to $\cR^+$ and are
\[
 P_3=Y^2X,\qquad P_5=YX P_3,\qquad P_6=XP_5.
\]
Consequently $X=P_6P_5^{-1}$ and $Y=P_5P_3^{-1}X^{-1}$ as claimed.
Closedness gives $\cR^+[q]\subset\cB_c$. If $\cR^+$ is infinite, its
orbit of $[q]$ has at most two points by Corollary~\ref{cor:finite}.
Every element of nonzero trace must then fix $[q]$, since interchanging
two lines forces zero trace.

\section{The trace alternatives}\label{sec:trace}
\subsection*{All factors are units}
Suppose $D$ and every $t_i$, $i\ge2$, are $p$-adic units. For any joint
limit $(X,Y)$ both traces are units and
$\det(YX-XY)\ne0$ since~\eqref{eq:iter} makes the valuation of
$\det H_{n+1}$ constant. Thus $\cR^+$ is finite. Otherwise $X,Y$
would preserve the line $[q]$ and their additive commutator would
be singular.

For $p=2$, reductions of $X,Y$ have trace one and determinant one
over $\mathbb F_2$. Both have order three and lie in the same cyclic
subgroup of $\SL_2(\mathbb F_2)\cong S_3$. In a finite subgroup of
$\SL_2(\mathbb Z_2)$ the kernel of reduction modulo two is central.
Indeed each element there squares into $I+4M_2(\mathbb Z_2)$, which
is torsion free. More generally a nonscalar or scalar matrix $I+p^h E$
with at least one unit entry in $E$ and $h$ as in Lemma~\ref{lem:ball}
has exact entrywise depth $h+1$ from $I$ after taking its $p$th power,
and depth $h$ after taking a power prime to $p$, by binomial expansion.
An involution in characteristic zero of determinant one is $\pm I$.
Thus $\langle X,Y\rangle$ is cyclic modulo a central subgroup and is
abelian, impossible.

For odd $p$, let $s_n=(t_n,t_{n+1})$. All accumulation points are of
the form $(\tr X,\tr(YX))$ with $X,Y\in\cR^+$, so there are only
finitely many. By~\eqref{eq:t} the evolution is
\[
 F(u,v)=(v,\,2+u^2(v-2)).
\]
It permutes this finite limit set, as every limit has a predecessor by
compactness. Hence for some $k\ge1$, $s_{n+k}-s_n\to0$ $p$-adically.
On each visited residue class modulo $p$ the map $F$ preserves the
supremum distance. Indeed $u$ and $v-2$ are units, and subtraction of
the second coordinates for two points congruent modulo $p$ gives
\[
 u^2(v-v')+(u+u')(v'-2)(u-u').
\]
The first output coordinate already records $v-v'$ and the multiplier
of $u-u'$ is a unit. Therefore the distances between $s_{n+k}$ and
$s_n$ are constant once below one. They must be zero, contradicting
$t_n\to+\infty$ over the reals.

\subsection*{A nonunit occurs}
Suppose $p\mid D$ or $p\mid t_i$ for some $i\ge2$.
By~\eqref{eq:iter} eventually $t_n\equiv2\bmod p$.
For a matrix $A$ put $\nu(A)=\min_{i,j}\vp(A_{ij})$.

If $p=2$, eventually $t_n\equiv2\bmod4$, so
$\vp(c_n)=n+O(1)$ and $\nu(H_n)\ge n^2/2-O(n)$.
The line $[q]$ is not an eigenline of $Z$ by Lemma~\ref{lem:quad}
and nonperiodicity. Hence
\[
 X_n=(t_nI+c_nZ+H_n)/2,\qquad
 l_n=\vp(\det(q,X_nq))=n+O(1).
\]
The scalar $t_n/2$ is a unit and $(2/t_n)X_n$ tends to $I$.
Take $k=l_n+C$ with $C$ from Lemma~\ref{lem:holes}. For large $n$,
$X_n\equiv Y_n\bmod 2^k$. The prefix of any $j$ whole level-$n$
blocks acts modulo $2^k$ as $X_n^j$. By Lemma~\ref{lem:ball} these
prefixes meet every class in the indicated ball modulo $2^k$, which
contradicts Lemma~\ref{lem:holes}.

For odd $p$, $\vp(c_n)$ stabilizes at a finite value and $H_n\to0$
by~\eqref{eq:iter}. Each joint limit has the form
\[
 X=Y=(tI+c'Z)/2,\qquad c'\ne0,\quad t\equiv2\bmod p .
\]
It has nonzero trace. If $\cR^+$ were infinite, $[q]$ would be an
eigenline of $X$, hence of $Z$, which is impossible as above.
Thus $X$ has finite order. Its reduction is unipotent, and the kernel
of reduction is torsion free by the same binomial calculation. Hence
$X^p=I$. Since $X$ is nonscalar it has a primitive $p$th root as an
eigenvalue. Its degree over $\Qp$ is $p-1$ by Eisenstein applied to
$\Phi_p(1+x)$, so $p=3$ and $t=-1$. This applies to every limit,
giving
\begin{equation}\label{eq:order3}
 p=3,\qquad t_n\longrightarrow-1,\qquad
 2v_3(c_n)+v_3(D)=1\quad\text{for all sufficiently large }n.
\end{equation}

\begin{remark}
This already settles the question for single digits $a\ne b$ by
elementary means. In that case $X_1,Y_1$ have determinant one and
$D=t_1^2(t_2-2)=t_1^2((ab)^2+(a+b)^2)$. A nonzero sum of two integer
squares has even $3$-adic valuation, by reduction modulo three after
dividing out their common power of three. This contradicts~\eqref{eq:order3}.
The next argument covers the unrestricted block case.
\end{remark}

\section{The order-three case}\label{sec:order}
We first extract a consequence of a measure rigidity theorem. It applies
to general digit words and gives a way to use the growth of the
$p$-adic coordinate alone.

\begin{proposition}\label{prop:box}
Fix $A\in\mathbb N$ and $c>0$. Let $\cP_{A,c}$ be the set of lines
$[q]$ for which \emph{some} word $w$ over $\{1,\dots,A\}$ has
$[M_i(w)q]\in\cB_c$ for every $i\ge0$. The number of classes modulo
$p^k$ meeting $\cP_{A,c}$ is $\exp(o(k))$ as $k\to\infty$.
\end{proposition}
\begin{proof}
For $x=[0;w_1,w_2,\ldots]$ put $r=(1,-x)^{\mathsf T}$.
Let $Q_i$ be the denominator of the $i$th convergent, $Q_0=1$.
The two rows of $M_i$ for $i\ge1$ are the successive numerator-denominator
pairs of orders $i-1$ and $i$. In particular
\[
 \|M_i r\|_\infty\le 1/Q_i,\quad
 \|M_i^{-\mathsf T}\|_\infty\le 2Q_i,\qquad
 Q_{i+1}\le(A+1)Q_i ,
\]
where the matrix norm is the induced norm. The first estimate follows
also by inserting the next complete quotient into the convergent formula.
The estimates hold at $i=0$.

Given $v\in\Z^2\setminus\{0\}$, set $B=\|v\|_\infty$ and
$e=|r^{\mathsf T}v|>0$. Decompose
$v=v_2(x,1)^{\mathsf T}+(r^{\mathsf T}v,0)^{\mathsf T}$. For the
quarter turn $J$ one has $M_i^{-\mathsf T}J=(\det M_i)^{-1}JM_i$.
Thus
\[
 \|M_i^{-\mathsf T}v\|_\infty\le B/Q_i+2Q_i e .
\]
Since $e\le2B$, choose $Q_i$ comparable to $\sqrt{B/e}$ within a
factor $2(A+1)$ using consecutive denominators. Applying the defining
bound to the integer vector $M_i^{-\mathsf T}v$ gives
\begin{equation}\label{eq:joint}
 B\,|r^{\mathsf T}v|\,|q^{\mathsf T}v|_p
             \ge c/(36(A+1)^2).
\end{equation}
If $q_1$ is a unit put $y=-q_2/q_1\in\Zp$. Use $v=(-b,-a)^{\mathsf T}$
in~\eqref{eq:joint} for $a\ge1$ and $b\ge0$. Then
\[
 \max(a,b)|ax-b|\,|ay-b|_p\ge c/(36(A+1)^2).
\]
By the uniform assertion of~\cite[Theorem 4.2, (4.4)]{BBEK}, the set of
such pairs $(x,y)\in[0,1]\times\Zp$ has upper box dimension zero.
Projection to $y$ is Lipschitz and this chart is isometric for $d_p$.
If $q_1$ is not a unit, the first coordinate of $A_{w_1}q$ is a unit
and its line belongs to $\cP_{A,c}$ by shifting the word. Apply the
finitely many inverse isometries $A_j^{-1}$ to the first chart.
Zero upper box dimension in this metric is the asserted class count.
\end{proof}

\subsection*{A choice of lattice at three}
Assume~\eqref{eq:order3}. All $c_n$ are units and $v_3(D)=1$.
Write $L=\mathbb Z_3^2$. Since $Z^2=DI$ and $v_3(\det Z)=1$,
$\ol Z$ modulo three is nonzero of rank one with image equal to its
kernel. The lattice $ZL$ is precisely the set of vectors reducing into
that line, as $3L=Z^2L\subset ZL$.

We may arrange $\ol q\notin\ker\ol Z$. If $q\in ZL$, replace $q$ by
$Z^{-1}q$ and every transfer $B$ at whole block boundaries by $Z^{-1}BZ$.
The new $q$ is integral and outside $ZL$ since the original $q$ is
primitive and $Z^2L=3L$. The conjugation fixes $Z$, and changes every
$H_n$ to $-H_n$ by~\eqref{eq:h}. Thus it just exchanges $X_n,Y_n$,
so the transformed block transfers remain integral and unimodular.
The original prefix lines all belong to $\cP_{A,c}$ for
$A$ the largest digit in either block.
The transformed lines still meet only $\exp(o(k))$ classes modulo $3^k$.
Indeed a fixed projective linear transformation over $\mathbb Q_3$ is
bi-Lipschitz for $d_3$, by the determinant formula and the uniform
upper and lower bounds on the norm of the image of a normalized vector.
In the following formulas we retain the same letters for the transformed
data. In particular the block of type zero is still denoted by $X_n$.

\subsection*{A leading term that moves the line}
Set $l_n=\nu(H_n)$. Then $l_n\to\infty$, $l_{n+2}=l_n+1$ and
$l_{n+1}\ge l_n$, by~\eqref{eq:h} and $v_3(D)=1$.
The errors $e_n=\det H_n$ have valuations $d_n$ with
$d_{n+1}=d_n+1$ and $d_n\ge2l_n$. From~\eqref{eq:t},
\[
 t_{n+1}+1=(t_n-1)(t_n+1)+e_n.
\]
For all large $n$ the coefficient $t_n-1$ is a unit. Hence
$v_3(t_n+1)\ge d_n$ for every sufficiently large $n$.
Otherwise the strictly smaller valuation would persist forever,
contradicting $t_n\to-1$.

Take the parity of indices $n$ for which $l_{n+1}=l_n+1$.
There is exactly one such parity by the two-step identity.
Then $K_n=3^{-l_n}H_n$ reduces to a nonzero matrix with
$\ol Z\ol K_n=0$. As its trace is zero and its image is in
$\ker\ol Z$, the matrix $\ol K_n$ is a nonzero scalar multiple of
$\ol Z$. For the prefix of three level-$n$ blocks, set $B_n=Y_n^2X_n$.
By Cayley--Hamilton,
\[
 B_n-I=(Y_n^3-I)+Y_n^2H_n,\qquad
 Y_n^3-I=(t_n+1)((t_n-1)Y_n-I).
\]
Modulo three $Y_n$ is $I$ plus a multiple of $\ol Z$ for all large $n$,
since $2Y_n=t_n I+c_n Z-H_n$ and $t_n\equiv-1\bmod3$.
Therefore $\ol Y_n^2\ol K_n=\ol K_n$. For $l_n\ge1$ we obtain
\begin{equation}\label{eq:move}
 B_n\equiv I\pmod{3^{l_n}},\qquad
 3^{-l_n}(B_n-I)\equiv K_n\pmod{3},\qquad
 v_3(\det(q,B_n q))=l_n .
\end{equation}
The last equality uses $\ol q\notin\ker\ol Z$, so that
$\ol K_n\ol q$ is nonzero and is not collinear with $\ol q$.

\subsection*{Independent choices of prefixes}
Choose a sufficiently large $n_0$ of that parity. For each subset
$E\subset\{0,\ldots,m-1\}$ consider the prefix of $w$ of digit length
\[
 k_E=\sum_{j\in E} 3L_{n_0+2j}.
\]
It is the concatenation, in decreasing order of $j$, of the corresponding
three-block prefixes. Indeed, when making the level-$n_0+2j$ choice
the number of blocks already read at this level is a sum of distinct
$3\cdot4^h$ with $h\ge1$. Its binary expansion consists of disjoint
pairs of ones followed by at least two zeros. Adding $0,1,2$ gives
binary digit sum parities $0,1,1$, the required three types. Thus its
matrix, with conjugation if used above, is the product of the $B_{n_0+2j}$
for $j\in E$ in \emph{increasing} order from left to right.

For two distinct subsets cancel their common factors of smaller index
than the first differing index $j$ by isometry. All larger factors are
the identity modulo $3^{l_{n_0}+j+1}$. The two remaining lines therefore
differ modulo this power by~\eqref{eq:move}. We have produced $2^m$
distinct classes modulo $3^{l_{n_0}+m}$, contradicting
Proposition~\ref{prop:box}. This finishes the order-three case.

\section{Consequences and scope}
We have proved Theorem~\ref{thm:main} for $w$ itself. If $w'$ is a limit
of shifts of $w$, every finite factor of $w$ occurs with bounded gaps
in $w'$, by uniform recurrence. In particular some shifts of $w'$ tend
to $w$. If $w'$ had a line satisfying a uniform constant, take the
corresponding shifted lines along a converging subsequence. The limit
line would satisfy the same constant for $w$ by closedness at each
fixed prefix length. This proves the full assertion.

\begin{corollary}\label{cor:plc}
Suppose a real number $\alpha$ has
$\inf_{m\ge1}m\|m\alpha\|_{\R/\Z}|m|_p>0$.
For every fixed pair $U,V$ as in Theorem~\ref{thm:main}, there is
a finite upper bound on the lengths of factors common to the continued
fraction digit word of $\alpha$ and $\varphi(\mathbf t)$.
\end{corollary}
\begin{proof}
The lower bound implies bounded partial quotients, since $|m|_p\le1$.
Unbounded common lengths would give positions tending to infinity with
unbounded common lengths as well, by discarding the first half of each
matched block. Pass to a converging subsequence of the tails together
with the projective coordinates obtained by starting at $(0,1)^{\mathsf T}$
and applying the preceding transfers. The word coordinate is in the
shift-orbit closure of $w$. Proposition 2 of~\cite{Bad} puts the limit
in $\Lmad$, a contradiction.
\end{proof}

This concerns occurrences inside a possibly nonrecurrent continued
fraction. The result of~\cite{BBEK} for eventually recurrent continued
fractions already covers the case where the original word itself is
Thue--Morse. The argument here uses uniform recurrence of the coded
language, with no recurrence assumed of the original continued fraction.
It does not classify all minimal subsets of $\Lmad$, nor prove the
$p$-adic Littlewood conjecture.

\appendix
\section{Elementary construction of the two multipliers}
For completeness, only pigeonhole arguments are needed for the
algebraic numbers used in Lemma~\ref{lem:quad}. Work with $D>0$
nonsquare. There are infinitely many distinct integer pairs $(x,y)$
with $y>0$ and $|x-y\sqrt D|\le 1/y$ by pigeonholing the fractional
parts of $j\sqrt D$, $0\le j\le N$, and letting $N$ tend to infinity.
The nonzero norms $x^2-Dy^2$ are bounded, so pass to an infinite
subsequence with common norm $h$ and common pair of residues modulo
$|h|$. The quotient of two distinct positive $x+y\sqrt D$ from this
subsequence belongs to $\Z[\sqrt D]$ by multiplying through by the
conjugate denominator. It has norm one and we can take it larger than
one. This gives the totally positive unit $\eta$.

Let $\delta\in\Zp$ be the root corresponding to the chosen embedding.
For each $m\ge1$ choose by pigeonhole a nonzero integer pair
$(x_m,y_m)$ of maximum norm at most $2p^{m/2}$ with
$x_m+\delta y_m\equiv0\bmod p^m$. Then $\gamma_m=x_m+y_m\sqrt D$
has norm $h_m p^m$ with $0<|h_m|\le4(1+D)$. Pass to a subsequence with
fixed $h_m=h$, fixed conjugate valuation $v_2(\gamma_m)$ (it is between
zero and $v_p(h)$), and common coefficient residues modulo the prime-to-$p$
part of $|h|$. For $n>m$ in this subsequence
$\rho=\gamma_n/\gamma_m$ has norm $p^{n-m}$ and valuations $n-m,0$.
The residue condition, after multiplication by $\ol{\gamma_m}$,
leaves only powers of $p$ in the denominators of the two rational
coefficients of $\rho$. Its trace is $p$-integral by the two valuations,
hence integral. Thus $\rho$ satisfies a monic quadratic with integer
coefficients. Taking $\beta=\rho^2$ gives the required total positivity
and $s=2(n-m)$.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\end{document}